\def\ptitle{Not every finite octal game is ultimately periodic}
\def\running{Not every finite octal game is ultimately periodic}
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{xcolor,booktabs,fancyhdr,enumitem}
\definecolor{ink}{HTML}{142F40}
\definecolor{teal}{HTML}{006861}
\definecolor{muted}{HTML}{526571}
\usepackage[colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal]{hyperref}
\hypersetup{pdfauthor={Adam Henriksson},pdftitle={\ptitle}}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\sffamily\color{muted}\thepage}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=1.65em}
\newcommand{\opening}[1]{\thispagestyle{first}
\noindent{\sffamily\small\color{teal}Preprint\hfill First version 12 December 2026, revised 25 December 2026}\par
\vspace{2pt}{\color{teal}\hrule height .85pt}
\vspace{19pt}
{\noindent\LARGE\bfseries\color{ink}#1\par}\vspace{10pt}
{\noindent\large Adam Henriksson\par}\vspace{13pt}}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{0pt}\setlength{\rightmargin}{.8em}}\item[]\small\textbf{\color{teal}Abstract.}\enspace}{\end{list}}
\newcommand{\xo}{\mathbin{\oplus}}
\newcommand{\mex}{\operatorname{mex}}
\newcommand{\HH}{\mathcal H}
\newcommand{\KK}{\mathcal K}
\newcommand{\sa}{\mathsf S}
\newcommand{\ta}{\mathsf T}
\begin{document}
\opening{Not every finite octal game is ultimately periodic}
\begin{abstract}
Guy asked whether the nim-sequence of every octal game with finitely many nonzero digits is ultimately periodic. We construct a finite octal game with bounded nim-values and an ultimately periodic set of losing heap sizes, but with a nim-sequence that is not ultimately periodic. Along an explicit arithmetic progression, one nim-value occurs precisely at indices that are powers of four. The construction implements a conjunctive grammar of Je\.z for the powers of four. Splitting a heap realizes addition of sets of integers. Moves leaving one heap test membership in the intersection of two sets. The computer-assisted proof has been verified in Lean~4, apart from an asymptotic estimate for the number of exceptional heap sizes. The results have not been independently reviewed.
\end{abstract}

\sect{Introduction}
In an octal game two players take turns moving on heaps of counters. The rules are given by octal digits $d_0,d_1,d_2,\ldots$. A move takes $k$ counters from one heap and leaves exactly $j$ nonempty heaps, where $j\in\{0,1,2\}$. This is allowed if the bit of weight $2^j$ is set in $d_k$. When $j=2$, any division of the remaining counters into two nonempty heaps is permitted. We require $d_0\in\{0,4\}$, so a move that removes no counters must split the heap. A player who cannot move loses. Octal games were introduced by Guy and Smith \cite{gs}, and a detailed account is given in \cite[Chapter 4]{ww}. An octal game is called finite if only finitely many of its digits are nonzero.

According to the theory of Sprague \cite{Spr} and Grundy \cite{Gru}, a heap of size $n$ can be replaced by a heap of a certain size $g(n)$ in the game of Nim. The number $g(n)$ is called the nim-value of the heap, and $g(0),g(1),g(2),\ldots$ is the nim-sequence of the game. An octal game is \emph{ultimately periodic} if there are integers $n_0\ge0$ and $p>0$ such that $g(n+p)=g(n)$ for every $n\ge n_0$. The nim-value of a position is the bitwise exclusive or $\xo$ of the heap values, that is, their binary sum without carries. A position is losing for the player to move exactly when its nim-value is zero.

Guy and Smith~\cite{gs} showed that the nim-sequence of a finite octal game is ultimately periodic as soon as it repeats itself over a sufficiently long range. Periodicity can therefore be proved by a finite computation, and this has been done for many games, sometimes with very long periods. For example, Flammenkamp found a period of length $328\,226\,140\,474$ for the game $\cdot106$ \cite{now}. Whether every finite octal game is ultimately periodic is Problem 2 in Guy's list of unsolved problems in combinatorial games \cite{Guy} and Problem A2 in Nowakowski's 2025 list \cite{now}. The following theorem gives a negative answer.

\begin{thm}\label{main}
Let $P=2^{72}$. There is a finite octal game whose nim-values satisfy $g(n)<P+2^{20}$ for every $n$ and, for every positive integer $z$,
\[
 g\big((10000z-1000)P+1417\big)=P+797
 \quad\Longleftrightarrow\quad z\in\{1,4,16,64,\ldots\}.
\]
Moreover, $g(n)=0$ exactly when $P\mid n$, for all sufficiently large $n$. The number of $n\le X$ with $g(n)\ne n\bmod P$ is $O((1+\log X)^2)$. In particular $g$ is not ultimately periodic.
\end{thm}

Thus the single-heap outcomes eventually repeat with period $P$, although the nim-values have no eventual period.

Bounded aperiodic nim-sequences were already known for games with infinitely many rules. Fox \cite{Fox} and Larsson and Fox \cite{LF} found bounded nonperiodic nim-sequences for subtraction games, where a player may remove any number of counters that belongs to a fixed infinite set. In hexadecimal games a heap may also be split into three heaps. For finite games of this kind the nim-values can be unbounded, and nim-sequences are known that are arithmetic periodic \cite{HN} or follow a pattern like that of a ruler \cite{GN}. Larsson and W\"astlund \cite{LW} showed that games with finitely many rules can simulate arbitrary computations if a move may change several heaps at the same time. In an octal game, however, every move concerns a single heap.

\paragraph{Concurrent work.}
Three related preprints appeared at about the same time as this paper. Two of them also give a negative answer to Guy's question. Gu \cite{Gu} reports a finite octal game with unbounded nim-values, which grow linearly on an arithmetic progression of heap sizes. The game of Eggimann and Grigoruk \cite{EG} is closer to the one constructed here. Its nim-values are at most 810, and on an arithmetic progression of heap sizes the value 810 occurs exactly at the terms whose index is a power of four. Their construction also uses sums and intersections of sets of integers to generate the powers of four. Long \cite{Long} extends their construction and reports that it is undecidable whether a given finite octal game is ultimately periodic.

\paragraph{The equation for the nim-values.}
Let $W$, $V$ and $K$ be the sets of all $k$ for which it is allowed to remove $k$ counters and to leave zero, one or two nonempty heaps, respectively. In the game constructed here these sets are finite and $d_0=0$. The nim-values are determined by $g(0)=0$ and, for $n>0$,
\begin{equation}\label{eq:mex}
g(n)=\mex\left(\begin{aligned}
 &\{0:n\in W\}\cup\{g(n-k):k\in V,\ k<n\}\\
 &{}\cup\{g(p)\xo g(q):p,q>0,\ n-p-q\in K\}
\end{aligned}\right),
\end{equation}
where $\mex$ denotes the least nonnegative integer that does not belong to the set. The value of a move is the nim-value of the position that it leads to, so the set on the right consists of the values of all moves from a heap of size $n$.

\paragraph{Idea of the construction.}
For most heap sizes $n$ the nim-value in the game is the residue $r=n\bmod P$. At selected places it is instead $P+h$, where $h$ is much smaller than $P$; such values are called high, and $h$ is called the label.

High values are produced by moves that split a heap. If the two new heaps have the high values $P+h$ and $P+h'$, then the value of the move is $h\xo h'$, which is small. Such a move can supply the residue $r$, which is otherwise missing, and then the mex is no longer $r$ but a high value. In this way high values at two places create a high value at a third place, and the size of the third heap is the sum of the first two sizes and the size of the removal. This is how the game adds integers. If only one of the two new heaps has a high value, then the value of the move is high as well, and moves of this kind are used to control which label appears. The difficulty is that a digit that permits a split permits \emph{every} way to divide the remaining counters into two nonempty heaps, and we have to make sure that none of them has an unwanted value.

Moves leaving one heap implement intersection. The construction of Je\.z involves four sets of integers, and for each of them there are two tests, at the residues $a_i$ and $b_i$. If a test succeeds, then there is a high value with the label $f_i$ at this residue. There is also a move from the place of the second test to the place of the first test. When both tests succeed, this move supplies $P+f_i$ at the last position of the second test. The mex there rises to $P+t_i$ for a second label $t_i$. Thus the label $t_i$ appears exactly when the integer passes both tests, and only this label is passed on to the next tests.

Section~\ref{sec:sets} describes the four sets of integers. Section~\ref{sec:seq} contains the parameters and the nim-sequence that the game is supposed to have, and Section~\ref{sec:code} gives the rules of the game. Sections \ref{sec:opening}, \ref{sec:splits} and \ref{sec:proof} prove that the sequence is correct. The arithmetic of the tables is checked by a finite computation (Lemma~\ref{arith}), and the rest of the proof is a uniform argument for all heap sizes. Section~\ref{sec:final} describes the verification in Lean and contains some concluding remarks.

\sect{Powers of four from sums and intersections}\label{sec:sets}
Je\.z \cite{jez} used the following construction to generate a non-regular language over a one-letter alphabet. Conjunctive grammars, introduced by Okhotin \cite{okh}, allow intersection as well as union and concatenation. Over a one-letter alphabet, concatenation corresponds to addition of sets of word lengths. For $i\in\{1,2,3,6\}$ let $X_i=\{i4^j:j\ge0\}$. The set of interest is $X_1$, the set of powers of four; the other three sets are needed to describe it. In the following table each entry $(p,q)$ stands for the sumset $X_p+X_q$. The two sets in row $i$ are denoted by $F_i$ and $G_i$, in this order. Put $J_i=\{i\}$ for $i=1,2,3$ and $J_6=\varnothing$.
\begin{equation}\label{grammar}
\begin{array}{c|cc}
i& F_i&G_i\\\hline
1 &(2,2)&(1,3)\\
2 &(6,2)&(1,1)\\
3 &(6,6)&(1,2)\\
6 &(3,3)&(1,2)
\end{array}
\qquad
 X_i=(F_i\cup J_i)\cap(G_i\cup J_i).
\end{equation}

The identity on the right can be verified row by row, using binary expansions in which the positions are numbered from zero. A number in $X_2+X_2$ either has two 1s, in different odd positions, or it is a power of four that is at least 4; a number in $X_1+X_3$ either has three 1s or it is a power of four that is at least 4. All powers of four from 4 on occur in both sets, and this gives row 1.

In row 2 the first set is twice $X_1+X_3$, and its smallest element is 8. The even numbers in $X_1+X_1$ other than 2 are exactly the numbers that are twice a member of $X_2+X_2$. So row 2 follows from row 1.

In the rows 3 and 6 the first set consists of sums of two numbers that both have exactly two 1s, in consecutive positions. The two pairs of positions are either disjoint, and then the sum has four 1s, or they are equal, and then the sum is the double of one of the summands. Each double has one 1 in an even position and one in an odd position. This bit pattern characterizes $X_1+X_2$, so the doubles are precisely the elements of the intersection. The doubles are $X_3\setminus\{3\}$ in row 3 and $X_6$ in row 6.

\sect{The parameters and the nim-sequence}\label{sec:seq}
Heap sizes are written as $bP+r$ with $0\le r<P$; here $b$ is the block and $r$ the residue. Set
\[
 m=2048,\quad N=512m,\quad B=2^{52},\quad P=NB,\quad
 L=8N+1,\quad D=B+L,\quad U=B/16,
\]
and define
\[
 R_j=jB+B/4+(j-1)L\quad(1\le j\le N-1),
 \qquad C(z)=10000z-1000 .
\]
Thus $D<R_1$, $R_{j+1}=R_j+D$, $R_{N-1}<P<R_{N-1}+D$, and $(N-1)L<B/500$.

We first specify a candidate sequence $g_*$. Section~\ref{sec:code} gives the rules, and Sections~\ref{sec:opening}--\ref{sec:proof} prove that $g_*$ is the resulting nim-sequence. A value is called \emph{ordinary} if it is equal to the residue of the heap size, and $g_*(n)$ is ordinary unless stated otherwise. A value $P+h$ at a heap size with residue $r$ is called a \emph{high} value of \emph{type} $(r,h)$ with the \emph{label} $h$. All labels lie in $[0,N)$. Ranges of blocks always include both endpoints.

\paragraph{Opening blocks.}
The first few blocks contain the following exceptions.
\begin{center}
\begin{tabular}{cll}
\toprule
Blocks & Residue & Value\\\midrule
$1,\ldots,9$ & $0$ & $P$\\
$1$ & $R_1$ & $0$\\
$1$ & $R_j$, \ $2\le j\le N-1$ & $R_{j-1}$\\
$2,3$ & $R_j$, \ $1\le j\le N-2$ & $P+j$\\
\bottomrule
\end{tabular}
\end{center}
The types of the high values in the table are denoted by $Z=(0,0)$ and $A_j=(R_j,j)$. They supply a large stock of labels at residues that are far apart from each other. The values in the two middle lines are below $P$ but not ordinary; they are called the low exceptions.

\paragraph{Eight fixed types.}
Let $w_0,\ldots,w_7$ be the numbers
\[
 (0,2047,682,1365,1570,477,1914,133),
\]
in this order, so that $w_0=0$. For $\ell=0,\ldots,7$ set $E_\ell=(256+16\ell)m+(w_\ell\bmod 2)$ and $q_\ell=4m+w_\ell$. Each of the blocks 500 through 509 contains a high value of type $(E_\ell,q_\ell)$ for every $\ell$.

\paragraph{Tests.}
The tests for the four sets $X_i$ use the numbers in the left table. The table on the right contains the copy data, which are used in the next paragraph. There is one row of copy data for each of the eight sets $F_i$ and $G_i$.
\begin{equation}\label{tables}
\begin{array}{c|rrrr}
 i & a_i&b_i&f_i&t_i\\\hline
1 &1346&1417&233&797\\
2 &1721&1871&352&995\\
3 &1860&1173&248&667\\
6 &2012&1191&297&519
\end{array}
\qquad
\begin{array}{c|rrrr}
 &x&u&y&v\\\hline
 F_1&5138&92&4867&1310\\
 G_1&5359&956&4493&1589\\
 F_2&4302&22&5640&1711\\
 G_2&6006&201&5668&1926\\
 F_3&5160&489&4693&1709\\
 G_3&5017&452&5883&1361\\
 F_6&4192&534&5503&1482\\
 G_6&5845&431&5321&1288
\end{array}
\end{equation}
For $z\ge1$ let $c_0=C(z)$. The tests for the integer $z$ are high values at the residues $a_i$ and $b_i$ in blocks near $c_0$, as given in the following table. If several conditions hold at the same residue, then the union of the blocks is taken.
\begin{center}
\begin{tabular}{llll}
\toprule
Condition & Residue & Blocks & Label\\ \midrule
$z\in F_i$ & $a_i$ & $c_0-50,\ldots,c_0-48$ & $f_i$\\
$z\in J_i$ & $a_i$ & $c_0-50,\ldots,c_0-41$ & $f_i$\\
$z\in G_i$ & $b_i$ & $c_0-2,\ldots,c_0$ & $f_i$ as modified below\\
$z\in J_i$ & $b_i$ & $c_0-9,\ldots,c_0$ & $f_i$ as modified below\\
\bottomrule
\end{tabular}
\end{center}
At $b_i$ in block $c_0$ the label is $t_i$ instead of $f_i$ if $z\in X_i$. By \eqref{grammar} there is a high value at this place whenever $z\in X_i$. So the high values at $a_i$ show whether $z\in F_i\cup J_i$, those at $b_i$ show whether $z\in G_i\cup J_i$, and the label $t_i$ shows whether $z$ belongs to both sets.

\paragraph{Copies.}
The label $t_i$ appears in a single block for each $z\in X_i$. To use it in the next tests, the game copies it to other residues. For each row of copy data, let $(p,q)$ be the corresponding entry of \eqref{grammar}. There is a high value of type $(x,u)$ in the blocks $C(z)+100$ and $C(z)+101$ for every $z\in X_p$, and a high value of type $(y,v)$ in these two blocks for every $z\in X_q$.

The eight fixed types, the tests and the copies use 32 residues, which are positive, distinct and smaller than $N$; they are called the \emph{output residues}. The labels that are possible at an output residue $r$ form a set $H_r$. This set has one element, except that $H_{b_i}=\{f_i,t_i\}$, where $f_i<t_i$. The only labels that occur at more than one output residue are the four labels $f_i$, and each of them occurs only at $a_i$ and $b_i$.

At all remaining heap sizes, including $n=0$, the value of $g_*$ is ordinary. Let
\[
 \HH=\{(r,h):h\in H_r\},\qquad \KK=\HH\cup\{Z\},
\]
where $r$ ranges over the 32 output residues. Note that the types $A_j$ do not belong to $\KK$.

\sect{The octal code}\label{sec:code}

\paragraph{Zero or one remaining heap.}
The set $W$ consists of all $k$ with $1\le k<16P$ except for $P+R_1$ and the multiples $2P,3P,\ldots,15P$.
The set $V$ is the union of the following three lists.
\begin{enumerate}
\item All $bP+d$ with $0\le b\le7$ and $1\le d<P$, except for $P+D$ and except for $d=P-D$ when $b\ge2$.
\item All $bP+d$ with $b\in\{30,60\}$, $1\le d<P$ and $d\notin\{P-D,P-R_1\}$.
\item The four numbers $50P+b_i-a_i$.
\end{enumerate}

\paragraph{Two remaining heaps.}
Apart from two auxiliary removals that are given at the end, all elements of $K$ have one of the two forms
\[
 \sa(e,c)=eP+c,\qquad
 \ta(e,j,c)=eP+c-R_j\quad(2\le j\le N-2),
\]
where $c$ is an integer with $|c|<N$, which may be negative. For an $\sa$ removal the \emph{matches} are the unordered pairs of types $(s,h),(s',h')\in\KK$, possibly equal, that satisfy
\[
 c=(h\xo h')-s-s'.
\]
For a $\ta$ removal the matches are the single types $(s,h)\in\KK$ that satisfy
\[
 c=(j\xo h)-s.
\]
The reason for this definition is the following. Suppose that the removal $\sa(e,c)$ splits a heap of size $n$ into two heaps of the types $(s,h)$ and $(s',h')$. Then $n$ has the residue $s+s'+c$ modulo $P$, and the value of the move is $h\xo h'$, so the equation says that the value of the move is equal to the residue of $n$; for $\ta(e,j,c)$ it says the same about a split into a heap of type $A_j$ and a heap of type $(s,h)$. A match that is stated for a removal below is a statement about its arithmetic only and does not restrict the moves that are allowed.

A removal is called \emph{admissible} if it is odd and satisfies the following conditions for every $(r,v)\in\HH$,
\begin{align}
\sa:\quad &c\ne r-s-(h\xo v) \quad\text{for all }(s,h)\in\KK, \label{excludeS}\\
\ta:\quad &c\ne r-(j\xo v),\qquad (j,c)\ne(2,0).\label{excludeT}
\end{align}
Here only the line that belongs to the form of the removal is required. The inequalities for $c$ make sure that no split into one high and one ordinary heap has the value $P+v$ at the residue $r$, and the condition $(j,c)\ne(2,0)$ excludes one more unwanted split; see the proof of Lemma~\ref{match}. An admissible removal without matches is called \emph{free}.

\paragraph{Main removals.}
The set $K$ contains the following removals. Each of them has exactly one match, which is also stated.
\begin{enumerate}
\item For each $\ell$ the removal $\ta(497,E_\ell,E_\ell)$ with match $Z$.
\item For $i=1,2,3$ the removals
$\ta(C(i)-53,a_i,a_i)$ and $\ta(C(i)-12,b_i,b_i)$ with match $Z$.
\item For each row of copy data let $r=a_i$ in row $F_i$ and $r=b_i$ in row $G_i$. The removal is
\[
 \sa(e,r-x-y),\qquad e=750\text{ in row }F_i,\quad e=798\text{ in row }G_i,
\]
with match $\{(x,u),(y,v)\}$. In each row $u\xo v=r$.
\item For each copy residue $s$ with input $p$ the removal
\[
 \ta(98,s\xo t_p,s-b_p)
 \quad\text{with match }(b_p,t_p).
\]
Here the input of $x$ is the first index in the corresponding entry $(p,q)$ of \eqref{grammar}, and the input of $y$ is the second index.
\end{enumerate}
The removals in the first two items produce the eight fixed types and the high values for $z\in J_i$; those in the third item add two integers and produce the high values for $z\in F_i$ and $z\in G_i$; those in the last item produce the copies.

\paragraph{Filling the gaps below a label.}
If the mex at an output residue $r$ is to be a high value with a label in $H_r$, then the high values with smaller labels must also be available. For each output residue $r$ and each $h$ with $0\le h<\max H_r$ and $h\notin H_r$, include a removal in $K$ for the request $(r,h)$. Different requests can use the same removal. In the first and the third of the following cases there is one candidate for each $\ell=0,\ldots,7$, and the first free one in this order is used.
\begin{enumerate}
\item If $r-h$ is even, use $\ta(100,j,r-(j\xo h))$ with $j=32m+w_\ell$.
\item If $r-h$ is odd and $r$ is one of the residues $E_\ell$, use $\sa(100,r-h)$.
\item In the remaining case use $\sa(100,r-E_\ell-(q_\ell\xo h))$.
\end{enumerate}
All the candidates in each case have the required parity.

\paragraph{Auxiliary removals.}
Finally $K$ contains the two numbers
\begin{equation}\label{aux}
 100P-D-2U,\qquad 100P-D-3R_1 ,
\end{equation}
which are needed for Lemma~\ref{availability}. All elements of $K$ are odd and lie strictly between $96P$ and $30000P$. The digits of the game are $d_k={\bf1}_W(k)+2{\bf1}_V(k)+4{\bf1}_K(k)$.

\begin{lem}[Finite arithmetic]\label{arith}
The 32 output residues are distinct and lie in $(0,N)$. The label sets $H_r$ have the sizes and overlaps specified in Section~\ref{sec:seq}. The 38 main removals are distinct, admissible and have exactly the indicated matches. Each of the 93\,381 requests for an additional removal has a free candidate, including those in the second case, where there is only one candidate. In the first and third cases the number $j\xo h$ or $q_\ell\xo h$, respectively, for the selected candidate is positive and is not one of the 32 output residues. Every removal in $K$ is odd and lies strictly between $96P$ and $30000P$. Including the two auxiliary removals in \eqref{aux}, $K$ has $78\,452$ elements.
\end{lem}
\begin{proof}
This is a finite computation with integers, and the tables \eqref{tables} and the list of the eight numbers $w_\ell$ contain all the data that it needs. The program \texttt{verify.py} first checks the ranges, the distinctness and the identities $u\xo v=r$. It finds the matches with the two lists
\[
 \big((h\xo h')-s-s'\big)_{\{(s,h),(s',h')\}\subseteq\KK},
 \qquad
 \big((j\xo h)-s\big)_{(s,h)\in\KK},
\]
where the first list runs over all unordered pairs, including pairs of equal types, and where the second list is made for each $j$ that is used. It also tabulates the numbers that are forbidden by the right sides of \eqref{excludeS} and \eqref{excludeT}. For each main removal it checks that $c$ occurs exactly once in the appropriate list, at the indicated match, and that $c$ is not forbidden. For each request it takes the first candidate for which $c$ is neither in the list nor forbidden. For a $\ta$ candidate it also requires $(j,c)\ne(2,0)$. At the end it counts the distinct removals. For this it is not necessary to go through the blocks or to write down the digits of the game. For comparison, the largest index of a nonzero digit is
\[
 136891954321577002810736641 .
\]

A second program, \texttt{replay.py}, starts from the actual sizes of the removals. It reconstructs the pairs of types that match and checks by modular arithmetic that all the high values that are needed are available. The Lean proof verifies the arithmetic needed to establish the recurrence. A separate Lean program counts the distinct elements of $K$ and computes the largest index.
\end{proof}

\sect{The opening and the availability of small values}\label{sec:opening}

We now check that $g_*$ satisfies \eqref{eq:mex} when the values of $g_*$ are inserted on the right side. All arguments that occur there are smaller than $n$, so this proves $g=g_*$ by induction. A value is called \emph{available} at $n$ if it is the value of some move, that is, if it belongs to the set on the right side of \eqref{eq:mex}. A move \emph{hits the residue} if its value is $n\bmod P$. At an ordinary heap size, $g_*(n)$ is correct if all values below the residue are available and no move hits the residue.

\begin{lem}\label{opening}
The equation holds for $1\le n\le96P$.
\end{lem}
\begin{proof}
All elements of $K$ are larger than $96P$, so there are no splits in this range.

\emph{Which moves hit the residue?} Consider a move from $n$ to a single heap $n-k$ with $k\in V$. If the value of $n-k$ is ordinary, then the move does not hit the residue, since $V$ contains no multiples of $P$. If the value of $n-k$ is high, then it is at least $P$, and the move does not hit the residue either. The low exception at $P+R_1$ has the value 0, so the residue can only be hit from there if $k\equiv-R_1\pmod P$. The elements of $V$ of this form are $lP-R_1$ with $1\le l\le8$, and they lead to hits exactly at $n=2P,3P,\ldots,9P$. The other low exceptions are $P+R_{j+1}$ with the value $R_j$, where $1\le j\le N-2$. Here a hit requires $k\equiv-D\pmod P$. The elements of $V$ of this form are $lP-D$ with $l=1,2$, and they lead to hits exactly at $n=2P+R_j$ and $n=3P+R_j$. Finally, removing the whole heap has the value 0. This hits the residue only at $n=P$, since $W$ does not contain the other multiples of $P$.

\emph{Blocks 0 and 1.} For $1\le n<P$ there are moves to all smaller heap sizes, and the whole heap can be removed, so all values below $n$ are available. At $n=P$ all values in $[0,P)$ are available, and $P$ is not. Now let $n=P+r$ with $0<r<P$. If $r=R_1$, then the value 0 is not available, because no smaller positive heap has the value 0 and $P+R_1\notin W$. If $r=R_j$ with $j\ge2$, then the value $R_{j-1}$ is not available. Indeed, the only smaller heap with this value is the heap $R_{j-1}$ in block 0, because the heap with the same residue in block 1 has a smaller value, and the step from $n$ to $R_{j-1}$ would be $P+D\notin V$. All smaller values are available by removing the whole heap or by moves to block 0, since $P+D$ is the only number $P+d$ with $1\le d<P$ that is missing in $V$. At every other residue $r$ all values below $r$ are available. For $0<w<r$ there is a move to the heap $w$ in block 0 unless $r-w=D$. In that case move to residue $w$ in block 1. The value there is $w$, since otherwise $w$ would be one of the $R_j$ and $r=R_{j+1}$ would be one of the cases that have already been treated.

\emph{Ordinary heap sizes in the blocks 2 to 96, and multiples of $P$.} Write $n=bP+r$ with $2\le b\le96$, $0<r<P$ and $n\le96P$. Then all $w$ with $0<w<r$ are available: if $r-w\ne P-D$, move to residue $w$ in block 0 when $b\le7$ and in block $b-3$ when $b\ge8$; if $r-w=P-D$, move to residue $w$ in the same block, where the value is ordinary because $w<D$. The value 0 is available by removing the whole heap up to block 15, and after that by a move to residue zero in the same block. Together with the list of hits this proves the equation at all positive residues where $g_*$ is ordinary.

Next consider the multiples $n=bP$. For $2\le b\le9$ all $w$ with $0<w<P$ are available. For $w=D$ and $w=P-D$ move to the block before, where these residues are ordinary; for all other $w$ move to block 0 if $b\le8$ and to block 5 if $b=9$. The residue 0 is hit, as shown above, and $P$ is not available, since all smaller heaps with this value are multiples of $P$. So the value is $P$. For $10\le b\le96$ the residue 0 is not hit, and the value is 0.

\emph{The high values in the blocks 2 and 3.} It remains to consider $n=bP+r$ with $b\in\{2,3\}$, $r=R_j$ and $1\le j\le N-2$. The values below $r$ are available as before, and $r$ itself is available because the residue is hit. Let $r<w<P$. In block 2 there is a move to the heap $w$ in block 0, since the missing step $P+D$ would require $w=r+P-D$, which is larger than $P$ because $r>D$. In block 3 the same works except when $w=r+D$, that is, when $w=R_{j+1}$. In this case use the ordinary value at $R_{N-1}$ in block 2 if $j=N-2$, and otherwise the low exception in block 1 at $R_{j+2}$, which is reached by a step of $2P-2D$. Thus all values below $P$ are available. The high values $P,\ldots,P+j-1$ are available by moves to the residues $0,R_1,\ldots,R_{j-1}$ in the same block. Any smaller heap with value $P+j$ has the same residue $r$ and cannot be reached. So the mex is $P+j$, as claimed.
\end{proof}

\begin{lem}\label{availability}
Let $n>96P$ have the residue $r$. Then all $w\in[0,P)$ other than $r$ are available. No move to a single heap and no removal of the whole heap hits the residue.
\end{lem}
\begin{proof}
The last statement follows from the list of hits in the previous proof and from the bound on $W$. To prove the first statement, let $d$ be the representative of $r-w$ in $[1,P-1]$.

Suppose first that $d\notin\{P-D,P-R_1\}$. Then there are moves to the two heaps $n-30P-d$ and $n-60P-d$. Both lie in block 35 or later and have the residue $w$. At a fixed residue after block 34, two high values are never exactly 30 blocks apart. Indeed, the runs of consecutive blocks in the definition of $g_*$ have length at most ten, and at a fixed residue the last block of the run for one $z$ and the first block of the run for the next $z$ differ by at least 9991. So at least one of the two heaps has the ordinary value $w$.

Now suppose that $d=P-D$ or $d=P-R_1$. First consider the move to $n-d$. If the value there is ordinary, it is $w$. If not, then it is a high value in block 500 or later, and $0<w<N$. For $d=P-D$ use the first split in \eqref{aux}, with one heap of size $U$. The other heap has the residue $U+w$, lies after the opening and is ordinary. The value of the move is $w$, since $w<U$ and $U$ is a power of two. For $d=P-R_1$ use the second split in \eqref{aux}, with one heap of size $P+R_2$, which has the value $R_1$. The other heap has the residue $R_1+w$, because $R_2=R_1+D$, and it is ordinary. The value of the move is again $w$, since $R_1$ is divisible by $B/4$ and $w<N$. In both cases the second heap lies after block 300, and its residue is too large to be an output residue.
\end{proof}

\sect{Which splits can change the mex?}\label{sec:splits}

\begin{lem}\label{match}
Consider a move that removes $k\in K$ counters from a heap of size $n$ and splits the rest into two nonempty heaps. It hits the residue exactly in the following two cases.
\begin{enumerate}
\item The removal is $\sa(e,c)$, and the two heaps are high of the two types in a match.
\item The removal is $\ta(e,j,c)$, one heap has type $A_j$, and the type of the other heap is a match.
\end{enumerate}
In particular the two auxiliary removals never hit the residue. Moreover, if $n$ has the residue $r$ and $(r,v)\in\HH$, then no split has the value $P+v$.
\end{lem}
\begin{proof}
Values below $P$ are called low. There are three cases.

\emph{Two low values.}
All $k\in K$ are odd. If both heaps have ordinary values, then the value of the move has the same parity as $n-k$, which is not the parity of $n$, so the move does not hit the residue. The low exception at $P+R_1$ has an even size and the value 0, so the same argument applies if one or both of the heaps are this exception. The other low exceptions, those at $P+R_j$ with $j\ge2$, are called shifted. Their value $R_{j-1}$ and their size have different parities. If both heaps are shifted exceptions, then the two changes of parity cancel, and the argument applies once more.

Now consider a shifted exception with residue $w+D$ and value $w=R_{j-1}$ together with an ordinary value $s$. If the move hits the residue, then
\[
 -D-k\equiv w+s-(w\xo s)=2(w\mathbin{\&}s)\pmod P ,
\]
where $\&$ is the bitwise and. The last 52 binary digits of $w$ are those of $B/4+(j-2)L$, so modulo $B$ the right side lies in
$[0,2NL]$ or in $B/2+[0,2NL]$. Now compare this with the left side modulo $B$.
For $\sa$ it is $-L-c$, which is negative and has absolute value at most $L+N$. For $\ta$ it is $B/4+(j'-1)L-L-c$, where $j'$ denotes the index of the removal. For the two numbers in \eqref{aux} it is $B/8$ and $3B/4$. None of these lies in the two intervals modulo $B$, so there is no hit.

The last pair of low values consists of the exception at $P+R_1$ and a shifted exception. A hit would require $k\equiv -R_1-D=-R_2\pmod P$. Among the given forms only $\ta$ with $(j,c)=(2,0)$ satisfies this, and it is excluded in \eqref{excludeT}.

\emph{Two high values.}
The value of the move is below $N$, since $N$ is a power of two. If it is equal to the residue of $n$, then the sum of $k$ and the residues of the two heaps lies in $[0,N)$ modulo $P$. First consider this sum modulo $B$. The residues of the types in $\KK$ are within $B/400$ of $0$, and those of the types $A_j$ are within $B/400$ of $B/4$. The numbers in $K$ are within $B/400$ of
\[
 0,\quad -B/4,\quad -B/8,\quad -3B/4
\]
for $\sa$, for $\ta$ and for the two auxiliary removals, respectively. All this is meant modulo $B$. Three errors of this size and the length of the interval $[0,N)$ add up to less than $B/8$. The sum can therefore only lie in the interval for $\sa$ with two types in $\KK$ and for $\ta$ with exactly one type $A_l$.

In the first case the expression that consists of the small residues, the labels and $c$ has absolute value less than $4N$. The congruence modulo $P$ is therefore an equality, and this is the equation for a match. In the second case the sum contains the contribution $R_l-R_j=(l-j)D$, which must be within $4N$ of a multiple of $P$. Any two different numbers among the $R_j$ have distance at least $D$ modulo $P$, so $l=j$, and what remains is the equation for a match of $\ta$. Conversely, a match gives a hit whenever there are two heaps of the given types with the right sum.

\emph{One high value.}
Here the value of the move is high, so it is not the residue. It remains to show that it is not $P+v$ if $n$ has the residue $r$ and $(r,v)\in\HH$. If $h$ is the label of the high heap, then the other heap would have the value $h\xo v<N$. Suppose first that the other heap is ordinary, so that $h\xo v$ is also its residue. As in the previous case it follows that the removal is $\sa$ and the high type belongs to $\KK$, or that the removal is $\ta$ and the high type is $A_j$. This contradicts \eqref{excludeS} or \eqref{excludeT}, respectively. The other heap cannot be a shifted exception, since the values of these are larger than $N$. If it is the exception with the value 0, then its residue is $R_1$, and the same calculation shows that the removal is $\ta$ with $j=1$ and that the high type belongs to $\KK$; but the index 1 is not allowed. Finally, if both values are low or both are high, then the value of the move is low and therefore not equal to $P+v$.
\end{proof}

\begin{lem}\label{pad}
If $g_*$ has a high value of type $(r,v)\in\HH$ at $n$, then each value $P+h$ with $0\le h<\max H_r$ and $h\notin H_r$ is available at $n$.
\end{lem}
\begin{proof}
Use the removal that was included for $r$ and $h$. If $r-h$ is even, take $2P+R_j$ as one of the two heaps, which has type $A_j$. The other heap then has the residue $j\xo h$ and lies 102 blocks before the block of $n$. Its residue is not an output residue by Lemma~\ref{arith}, so it is ordinary. If $r-h$ is odd and $r$ is one of the $E_\ell$, take $P$ as one of the heaps, which has type $Z$. The other heap has the residue $h$ and lies in one of the blocks 399 through 408. There are no high values in these blocks, so it is ordinary even if $h$ is an output residue. In the remaining case take $500P+E_\ell$ as one of the heaps, which has the label $q_\ell$. The other heap has the residue $q_\ell\xo h$, which is not an output residue, and it lies 600 blocks before the block of $n$. The block of $n$ is at least $C(1)-50$ here, so the other heap lies far after the opening and is ordinary. In all three cases both heaps are nonempty and the value of the move is $P+h$.
\end{proof}

\sect{Proof of the theorem}\label{sec:proof}
We first determine for which $n>96P$ a split hits the residue, when the values of the smaller heaps are given by $g_*$. By Lemmas \ref{arith} and \ref{match} this is only possible with a main removal and with two heaps of the types in its match.

For the first two kinds of main removals the two heaps have the types $Z$ and $A_j$. The type $Z$ occurs in the blocks $1,\ldots,9$ and $A_j$ occurs in the blocks 2 and 3, so the sum of the two blocks takes the values $3,\ldots,12$. The removals of the first kind therefore hit exactly the residues $E_\ell$ in the blocks 500 through 509. The removals of the second kind hit exactly the high values for $z\in J_i$, since their block offsets are $C(i)-53$ and $C(i)-12$. In these computations the residues add up exactly to the given residue; there is no carry into the next block once $c-R_j$ is included.

Consider next a copy residue $s$ with input $p$. Its main removal uses the types $(b_p,t_p)$ and $A_{s\xo t_p}$. The first type occurs exactly in the blocks $C(z)$ with $z\in X_p$, and the second type occurs in the blocks 2 and 3. Adding the 98 blocks of the removal gives exactly the two blocks $C(z)+100$ and $C(z)+101$ of the copies, with the residue $s$.

Finally consider the main removal for a row of copy data. The two heaps are copies that belong to two integers $z_1$ and $z_2$, and the sum of their blocks is
\[
 C(z_1)+C(z_2)+200+\epsilon=C(z_1+z_2)-800+\epsilon,
 \qquad \epsilon\in\{0,1,2\}.
\]
All three values of $\epsilon$ occur for every pair $z_1,z_2$. The removal adds 750 or 798 blocks and changes the sum $x+y$ of the residues to $a_i$ or $b_i$, respectively. With $z=z_1+z_2$ this gives exactly the runs of three blocks that belong to the conditions $z\in F_i$ and $z\in G_i$. This accounts for every hit, also when two runs of the same test overlap. Hence for $n>96P$ a split hits the residue exactly when $g_*(n)$ is high.

We also need to know when a move to a single heap leads from one high value to another one with a label that matters. All elements of $V$ are smaller than $61P$. The fixed types lie more than 61 blocks after the opening, the tests and copies lie more than 61 blocks after the fixed types, and the high values for different integers $z$ lie in windows that are more than 61 blocks apart. So a move can only connect two high values in the same window. If they have the same residue, then the step would be a multiple of $P$, and $V$ does not contain such numbers. If they have different residues, then the only label that can occur at both of them is $f_i$ at the residues $a_i$ and $b_i$. The high value at $a_i$ comes first, and the difference between the two heap sizes has the form
\[
 lP+b_i-a_i,\qquad 32\le l\le50 .
\]
The only number of this form in $V$ is $50P+b_i-a_i$, since the four differences $b_i-a_i$ are distinct. The corresponding move leads from $b_i$ in block $C(z)$ to $a_i$ in block $C(z)-50$, and both places have high values exactly when both tests for $z$ succeed. By \eqref{grammar} this is the case exactly for $z\in X_i$; the label at the earlier place is always $f_i$.

\begin{proof}[Proof of Theorem~\ref{main}]
We first show that $g_*$ satisfies \eqref{eq:mex}. The initial value is $g_*(0)=0$, and Lemma~\ref{opening} covers $1\le n\le96P$. Let $n>96P$ have the residue $r$. If $g_*(n)$ is ordinary, then all values in $[0,P)$ other than $r$ are available by Lemma~\ref{availability}, and no move hits the residue, so the mex is $r$.

If $g_*(n)$ is high, then a split hits the residue, and all values below $P$ are available. The high values with a label $h<\max H_r$, $h\notin H_r$, are available by Lemma~\ref{pad}. By Lemma~\ref{match} no split has a value $P+v$ with $v\in H_r$, so such a value can only come from a move to a single heap. As shown above, this happens only at $b_i$ in block $C(z)$ with $z\in X_i$. There $P+f_i$ is available and $P+t_i$ is not, so the mex is $P+t_i$. In all other cases the mex is $P+v$, where $v$ is the least label in $H_r$. In both cases this is the value of $g_*(n)$. Hence $g_*$ satisfies \eqref{eq:mex} for all $n>0$, and since every move leads to smaller heaps, $g=g_*$.

The bound on $g$ and the statement about its zeros follow directly from the definition of $g_*$. Each $X_i$ contains $O(1+\log X)$ integers up to $X$, so each sumset $X_p+X_q$ contains $O((1+\log X)^2)$ of them. Each such integer $z$ contributes a bounded number of heap sizes with $g(n)\ne n\bmod P$, and the opening and the fixed types contribute finitely many. This proves the estimate. The displayed equivalence is the rule for the label at $b_1=1417$ in block $C(z)$, since $t_1=797$ and $X_1$ is the set of powers of four.

Suppose finally that $g$ were ultimately periodic. Then its restriction to the arithmetic progression $(10000z-1000)P+1417$, $z=1,2,\ldots$, would be ultimately periodic as well. But the value $P+797$ occurs infinitely often in this progression, and the gaps between its occurrences are unbounded, a contradiction.
\end{proof}

\newpage
\sect{Verification and remarks}\label{sec:final}

\paragraph{Verification in Lean.}
The Lean formalization uses Lean 4.24.0 \cite{dMU} and its standard library. According to the theorem \texttt{OctalGame.counterexample} there is a finite octal game such that $g(n)<2^{72}+2^{20}$ for every $n$, the outcome of a single heap of size $n$ is ultimately periodic in $n$, and the nim-sequence is not ultimately periodic. The theorem \texttt{OctalGame.Direct.detects\_powers} is the displayed equivalence in Theorem~\ref{main}, and \texttt{OctalGame.Direct.zero\_positions} says that $g(n)=0$ exactly when $P\mid n$ for all $n\ge10P$. The Lean kernel checks the finite certificates used in the proof. The estimate for the number of $n\le X$ with $g(n)\ne n\bmod P$ is the only assertion of Theorem~\ref{main} proved solely in the text.

\paragraph{Concluding remarks.}
The last nonzero digit of the game has index about $1.4\cdot10^{26}$. How small can this index be for a finite octal game whose nim-sequence has no eventual period? The construction leaves open the periodicity of particular short games such as $\cdot6$ \cite{now}.

\paragraph{Use of AI tools.}
The research, the programs and a draft of this paper were developed with the assistance of AI models. The main AI contributions to the proof came from GPT-6.3 Astra. The author is responsible for the content.

\paragraph{Data availability.}
The \href{https://zenodo.org/records/25617982}{accompanying archive} contains the tables in \texttt{certificate.json}, the programs \texttt{verify.py} and \texttt{replay.py}, and the Lean proof in single-file and modular form. The README gives the verification commands.

\end{document}